\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\usepackage{authblk}
\usepackage{natbib}
\usepackage{tikz}
\usepackage{graphicx}
\usepackage{subcaption}
\usetikzlibrary{calc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\title{\bf Domination versus Packing in $P_5$-Free Graphs and
       $P_6$-Free Subcubic Graphs \thanks{This research was supported in part by the National Natural Science Foundation of China (Grant No. 12601663) and the Science and Technology Commission of Shanghai Municipality (Grant No. 22DZ2229014).}}
\author{\bf Jialin He \footnote{Email: jlhe@math.ecnu.edu.cn}}
    \author{Yuhan Ma\footnote{Corresponding author. Email: \texttt{kid4068@163.com}}}
\affil{{\footnotesize School of Mathematical Sciences, Key Laboratory of MEA, Shanghai Key Laboratory of PMMP, and Nantong Institute for Applied Mathematics and Artificial Intelligence, East China Normal University, Shanghai 200241, China}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $\gamma(G)$ and $\rho(G)$ denote the domination number and the
packing number of a graph $G$, respectively. We answer two questions
of Henning, Maniya, and Pradhan concerning graphs with no long induced
paths. First, we prove that every connected $P_6$-free subcubic graph satisfies $\gamma(G)\leq 2\rho(G)$ apart from three graphs, and we find that equality holds if and only if $G$ has diameter at most two and has no universal vertex. Second, we prove that every connected $P_5$-free graph $G$ of order at least two satisfies
$\gamma(G)\leq\Delta(G)\leq(\Delta(G)-1)\rho(G)+1$.
Equality in the first inequality holds precisely for $C_4$, $C_5$,
and the coronas $K_r\circ K_1$ with $r\geq 1$. Consequently, the
equality $\gamma(G)=\Delta(G)=(\Delta(G)-1)\rho(G)+1$ holds precisely for
$K_2$, $C_4$, and $C_5$.
\end{abstract}



\section{Introduction}

All graphs considered in this paper are finite, simple, and undirected. For a graph $G$, we use $V(G)$ and $E(G)$ to denote the vertex set and the edge set of $G$, respectively. Two vertices $u$ and $v$ of $G$ are \textit{adjacent} if $uv\in E(G)$. The \textit{neighbors} of $v$ in $G$ are the vertices adjacent to $v$ in $G$.  The \textit{open neighborhood} \( N_G(v) \) of a vertex \( v \) in \( G \) is the set of neighbors of \( v \), while the \textit{closed neighborhood} of \( v \) is the set \( N_G[v] = \{v\} \cup N_G(v) \). A vertex $v \in V(G)$ is called a \emph{universal vertex} if it is adjacent to every other vertex of $G$, or equivalently,
if $N_G[v] = V(G)$. The \textit{degree} of a vertex $v$ in $G$ is the number of vertices adjacent to $v$ in $G$, and is denoted by $deg_G(v)$. The maximum degree of $G$ is the value max$\{deg_G(v):v\in V (G)\}$ and is denoted by $\Delta(G)$. A \textit{cubic graph} is a graph in which every vertex has degree 3, while a \textit{subcubic graph} is a graph in which every vertex has degree at most 3. We use
$P_n, C_n$ and $K_n$ to denote the path, the cycle, and the complete graph, respectively, on $n$ vertices. For vertex-disjoint graphs $G$ and $H$, their \emph{disjoint union},
denoted by $G \cup H$, is the graph with vertex set
$V(G) \cup V(H)$ and edge set $E(G) \cup E(H)$.
For a positive integer $k$, we write $kG$ for the disjoint
union of $k$ copies of $G$. We follow \cite{Diestel2025} for terminology not defined here.

For a set $X\subseteq V(G)$, the subgraph induced by $X$ is denoted by $G[X]$. A graph is $H$-\emph{free} if it contains no induced subgraph isomorphic to $H$. For $U\subseteq V(G)$, write
$N_G[U]=\bigcup_{u\in U}N_G[u]$.
A set $U\subseteq V(G)$ \emph{dominates} $X\subseteq V(G)$ if
$X\subseteq N_G[U]$. A \emph{dominating set} of $G$ is a set that dominates $V(G)$, and the \emph{domination number} $\gamma(G)$ is the minimum size of such a set. A subgraph $H$ of $G$ is \emph{dominating} if $V(H)$ dominates $V(G)$. For vertices $u,v$ in the same component of $G$, let $d_G(u,v)$ be the length of a shortest $u$--$v$ path. Set $d_G(u,v)=\infty$ when $u$ and $v$ lie in different components. For a connected graph $G$, its \emph{diameter} is
$\operatorname{diam}(G)
=\max\{d_G(u,v):u,v\in V(G)\}$. A \emph{packing} of $G$ is a set $S\subseteq V(G)$ such that $d_G(u,v)\geq 3$ for every two distinct vertices $u,v\in S$. The \emph{packing number} $\rho(G)$ is the maximum size of a packing.
For a graph $H$, its \emph{corona} $H\circ K_1$ is obtained by adding,
for each vertex $v\in V(H)$, a new vertex $v'$ adjacent only
to $v$. Domination and packing are classical dual covering and separation parameters, and their relation has been studied extensively; see, for example, \cite{BurgerHenningVanVuuren2009,Harary1970,HaynesEtAl2020,
HaynesEtAl2021,HaynesEtAl2023,MeirMoon1975,ToppVolkmann1991}.

Every dominating set intersects the closed neighborhood of each member of a
packing. Consequently, $\rho(G)\leq \gamma(G)$ for every graph $G$. Equality holds for trees by the classical theorem of Meir and Moon~\cite{MeirMoon1975}, but the ratio $\gamma(G)/\rho(G)$ is unbounded over general graphs~\cite{BurgerHenningVanVuuren2009}. A natural way to bound $\gamma(G)/\rho(G)$ is to impose a degree
or structural restriction. For every connected graph $G$ of
order at least two, Henning, L{\"o}wenstein, and Rautenbach
\cite{HenningEtAl2011} established $\gamma(G)\leq\Delta(G)\rho(G)$. They also characterized the connected subcubic graphs satisfying $\gamma(G)=3\rho(G)$, which are precisely the three graphs denoted here by $G_1$, $G_2$, and $G_3$ (see Figure~\ref{excption}). They conjectured that $\gamma(G)\le2\rho(G)$ for every
connected subcubic graph other than $G_1$, $G_2$, and $G_3$.
Bonamy et al.~\cite[Theorem~1.12]{bonamy2025graph} constructed
infinitely many connected subcubic graphs satisfying
$\gamma(G)=2\rho(G)+1$. More recently, Huh and Kim
\cite[Theorem~4.6]{huh2026new} exhibited connected cubic graphs
with $\gamma(G)>2\rho(G)+1$. 

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1, every node/.style={circle, draw, inner sep=1.8pt, fill=white}]
\node (a) at (0,2) {};
\node (b) at (-0.8,1.3) {};
\node (c) at (-1.6,0.6) {};
\node (d) at (-0.8,-0.1) {};
\node (e) at (0,-0.8) {};
\node (f) at (0.8,-0.1) {};
\node (g) at (1.6,0.6) {};
\node (h) at (0.8,1.3) {};

\draw (a)--(b)--(c)--(d)--(e)--(f)--(g)--(h)--(a);

\draw (a)--(e);
\draw (d)--(g);
\draw (c)--(f);
\draw (h)--(b);

\node[draw=none] at (0,-1.7)
{\large $(a)\ G_1$};

\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=1, every node/.style={circle, draw, inner sep=1.8pt, fill=white}]

\node (a) at (0,2) {};
\node (b) at (-0.8,1.3) {};
\node (c) at (-1.6,0.6) {};
\node (d) at (-0.8,-0.1) {};
\node (e) at (0,-0.8) {};
\node (f) at (0.8,-0.1) {};
\node (g) at (1.6,0.6) {};
\node (h) at (0.8,1.3) {};

\draw (a)--(b)--(c)--(d)--(e)--(f)--(g)--(h)--(a);

\draw (a)--(e);
\draw (c)--(g);
\draw (b)--(f);
\draw (h)--(d);

\node[draw=none] at (0,-1.7)
{\large $(b)\ G_2$};

\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=1, every node/.style={circle, draw, inner sep=1.8pt, fill=white}]

\node (a) at (0,2) {};
\node (b) at (-1.4,0.8) {};
\node (c) at (-0.7, -0.8) {};
\node (d) at (0.7,-0.8) {};
\node (e) at (1.4,0.8) {};

\node (f) at (0,1.5) {};
\node (g) at (-0.9,0.7) {};
\node (h) at (0.9,0.7) {};
\node (i) at (-0.45,-0.4) {};
\node (j) at (0.45,-0.4) {};

\draw (a)--(b)--(c)--(d)--(e)--(a);

\draw (f)--(i);
\draw (f)--(j);
\draw (g)--(h);
\draw (g)--(j);
\draw (h)--(i);

\draw (a)--(f);
\draw (b)--(g);
\draw (e)--(h);
\draw (c)--(i);
\draw (d)--(j);

\node[draw=none] at (0,-1.7)
{\large $(c)\ G_3$};

\end{tikzpicture}
\caption{The graphs $G_1,G_2$ and $G_3$.}
\label{excption}
\end{figure}

Within the class of subcubic graphs, the bound
$\gamma(G) \le 2\rho(G)$ is known for claw-free graphs~\cite{HenningEtAl2011}, cactus graphs
\cite{LowensteinEtAl2013}, and biconvex graphs~\cite{GomezGutierrez2025}.
G\'omez and Guti\'errez~\cite{GomezGutierrez2025} also obtained the bound
$\gamma(G)\leq \frac{120}{49}\rho(G)$ for bipartite cubic graphs and studied the corresponding relation in maximal outerplanar graphs. Further results on packings in regular and cubic graphs can be found in
\cite{GoddardHenning2024,HenningKlostermeyer2018}.

Henning, Maniya, and Pradhan~\cite[Theorem~3]{HMP2026}
proved that $\gamma(G)\leq2\rho(G)$ for every connected
$P_5$-free subcubic graph. Their Theorems~4 and~5 give analogous
bounds for connected subcubic graphs excluding $2K_2\cup K_1$
or $P_3\cup P_2$ as an induced subgraph, with the respective
exceptional graphs specified in those results. We consider the
following questions from their concluding section.

\begin{description}
    \item[\textup{(Q1)}]
    Does every connected $P_6$-free subcubic graph $G$ with
    $G\not\cong G_i$ for $i=1,2,3$ satisfy $\gamma(G)\leq2\rho(G)$?

    \item[\textup{(Q2)}]
    Does every connected $P_5$-free graph $G$ of order at least
    two satisfy $\gamma(G)\leq(\Delta(G)-1)\rho(G)+1$?
\end{description}

The second question restricts a conjecture of G{\'o}mez and
Guti{\'e}rrez~\cite[Conjecture~2]{GomezGutierrez2025} to
$P_5$-free graphs. The connected cubic examples of
Huh and Kim~\cite[Theorem~4.6]{huh2026new} refute the conjecture
on general connected graphs, since for those examples
$\gamma(G)>2\rho(G)+1=(\Delta(G)-1)\rho(G)+1$.

Our first result answers \textup{(Q1)} and determines when the
factor-two bound is attained.

\begin{theorem}\label{thm:P6-subcubic}
Let $G$ be a connected $P_6$-free subcubic graph with
$G\not\cong G_i$ for $i=1,2,3$. Then $\gamma(G)\leq 2\rho(G)$.
Equality holds if and only if $G$ has diameter at most two
and has no universal vertex.
\end{theorem}

For \textup{(Q2)}, we establish the following stronger bound. The inequality $\gamma(G)\le\Delta(G)$ follows readily
from the dominating-subgraph theorem of Bacs\'o and Tuza \cite{BT1990}.
We include a short proof and characterize all graphs
attaining equality.

\begin{theorem}\label{thm:P5-general}
Let $G$ be a connected $P_5$-free graph of order at least two.
Then
\[
\gamma(G) \le \Delta(G) \le (\Delta(G)-1)\rho(G)+1.
\]
Equality in the first inequality holds if and only if
$G \cong C_4$, $G \cong C_5$, or $G \cong K_r \circ K_1$
for some integer $r \ge 1$.
Equality in the second inequality holds if and only if
$\operatorname{diam}(G) \le 2$.
In particular, both inequalities are equalities if and only if
$G \cong K_2$, $G \cong C_4$, or $G \cong C_5$.
\end{theorem}

Theorem~\ref{thm:P5-general} answers \textup{(Q2)} and determines the equality cases. Section~\ref{sec:P6-proof} proves Theorem~\ref{thm:P6-subcubic}. Section~\ref{sec:P5-proof} establishes all parts of Theorem~\ref{thm:P5-general},
and Section~\ref{sec:conclusion} concludes with further questions.

\section{The \texorpdfstring{$P_6$}{P6}-free subcubic case}\label{sec:P6-proof}

We first bound the domination number of connected $P_6$-free
subcubic graphs and identify the graph attaining the bound.
We use the following characterization.
\begin{lemma}[\cite{HP2010}]\label{thm:HP}
A graph $G$ is $P_6$-free if and only if every connected induced
subgraph $H$ of $G$ of order at least two has either a dominating
induced $C_6$ or a dominating complete bipartite subgraph.
The complete bipartite subgraph need not be induced in $H$.
\end{lemma}

Now we have the following domination bound.
\begin{lemma}\label{lem:gamma4}
Let $G$ be a connected $P_6$-free subcubic graph.
Then $\gamma(G)\leq4$, with equality if and only if
$G\cong C_4\circ K_1$. In the equality case, $\rho(G)=4$.
\end{lemma}

\begin{proof}
The Lemma holds immediately for $G\cong K_1$. Assume that $G$ has
order at least two and apply Lemma~\ref{thm:HP}.
First suppose that $G$ has a dominating induced cycle $C$ of
length six. Every vertex outside $C$ has at least two neighbors
on $C$. Indeed, if $x$ had a unique neighbor $v_1$ on $C$, then
$x,v_1,v_2,v_3,v_4,v_5$, with the vertices $v_i$ listed in cyclic
order starting at $v_1$, would induce a $P_6$. Since $C$ is an induced cycle, each vertex of $C$ has exactly
two neighbors on $C$. As $G$ is subcubic, each such vertex
has at most one neighbor outside $C$. Thus at most six edges
join $V(C)$ to $V(G)\setminus V(C)$. On the other hand,
every vertex outside $C$ has at least two neighbors on $C$,
as shown above. Therefore there are at most three vertices
outside $C$.

Since $G$ is subcubic, $\Delta(G)\leq 3$. If there are three vertices outside $C$, their neighborhoods
on $C$ are pairwise disjoint, since each vertex of $C$ has
at most one neighbor outside $C$.
Each of these neighborhoods contains at least two vertices,
so together they cover all six vertices of $C$.
Hence the three outside vertices form a dominating set. If there
are one or two outside vertices, choose a neighbor $v$ on $C$
of one of them and the vertex opposite $v$ on $C$. This pair
dominates $C$ and at least one outside vertex. Adding any
remaining undominated vertex gives a dominating set of size
at most three. If $V(G)=V(C)$, a pair of opposite vertices
dominates $G$.

Now suppose that $G$ has a dominating complete bipartite
subgraph $H$ with parts $A,B$, where $1\leq |A|\leq |B|\leq3$.
If $|V(H)|\leq3$, then $V(H)$ is a dominating set of size at
most three. If $H\cong K_{1,3}$ or $H\cong K_{2,3}$, every
vertex in $A$ already has three neighbors in $B$. Thus every
vertex outside $H$ has a neighbor in $B$, so $B$ dominates $G$.
If $H\cong K_{3,3}$, all vertices of $H$ have degree three
in $H$. The domination property gives $G=H$, and one vertex
from each part dominates $G$.

It remains to consider $H\cong K_{2,2}$. Here $V(H)$ dominates
$G$, so $\gamma(G)\leq4$. Suppose that $\gamma(G)=4$.
For each $v\in V(H)$ there exists a vertex $x_v$ such that
$N_G[x_v]\cap V(H)=\{v\}$. Otherwise,
$V(H)\setminus\{v\}$ would dominate $G$. Every such $x_v$
lies outside $H$, since each vertex of $H$ has two neighbors
in $H$. The vertices $x_v$ are distinct. Each $v$ now has
three neighbors, so its only neighbor outside $H$ is $x_v$,
and $G[V(H)]$ is an induced $C_4$. Since $H$ dominates $G$,
the vertices $x_v$ are all the vertices outside $H$.

If $x_u$ and $x_v$ are adjacent for distinct $u,v\in V(H)$,
then $\{x_u\}\cup\bigl(V(H)\setminus\{u,v\}\bigr)$
dominates $G$. Indeed, any two vertices of the four-cycle
dominate the cycle. They also dominate their own outside
neighbors, while $x_u$ dominates itself and $x_v$.
This contradicts $\gamma(G)=4$. Thus the vertices outside
$H$ form an independent set, and $G\cong C_4\circ K_1$.

Conversely, in $C_4\circ K_1$ an induced path contains at most
three cycle vertices and at most two leaves. The graph is
therefore $P_6$-free. Each leaf and its neighbor form a pair
that every dominating set must meet, and the four cycle
vertices form a dominating set. Hence $\gamma(G)=4$.
The four leaves form a packing, so
$4\leq\rho(G)\leq\gamma(G)=4$.
\end{proof}

\noindent\textbf{Proof of Theorem~\ref{thm:P6-subcubic}.} 
If $G\cong K_1$, then $\gamma(G)=\rho(G)=1$, so the
inequality is strict. Assume that $G$ has order at least two.
If $\rho(G)=1$, then \cite[Corollary~1]{HMP2026} gives
$\gamma(G)\leq2$, since $G\not\cong G_i$ for $i=1,2,3$.
Suppose that $\rho(G)\geq2$. If $\gamma(G)\leq3$, then
$\gamma(G)<2\rho(G)$. If $\gamma(G)=4$, then
Lemma~\ref{lem:gamma4} gives $\rho(G)=4$,
so the inequality is again strict.

Thus equality holds precisely when $\rho(G)=1$ and
$\gamma(G)=2$. Since $G$ is connected, the condition $\rho(G)=1$
is equivalent to $\operatorname{diam}(G)\leq2$. In this case
$\gamma(G)\leq2$, and $\gamma(G)=1$ holds precisely when
$G$ has a universal vertex. This proves the equality statement. \qed

\section{The degree bound for \texorpdfstring{$P_5$}{P5}-free graphs}\label{sec:P5-proof}
We now prove Theorem~\ref{thm:P5-general} and deduce
\textup{(Q2)}. The order assumption is necessary. For $K_1$,
we have $\gamma(K_1)=\rho(K_1)=1$ and $\Delta(K_1)=0$,
so both $\gamma(G)\leq\Delta(G)$ and the bound in
\textup{(Q2)} fail.
For this purpose, we use the following lemma of Bacsó and Tuza \cite{BT1990}.
\begin{lemma}[\cite{BT1990}]\label{P5character}
Every connected $P_5$-free graph contains either a dominating clique or a
dominating induced path $P_3$.
\end{lemma}

\begin{lemma}\label{clique1}
Let $G$ be a connected graph of order at least two with maximum degree
$\Delta$. If $G$ contains a dominating clique, then $\gamma(G)\leq \Delta$.
\end{lemma}

\begin{proof}
Let $C$ be a dominating clique in $G$. If $|C|\leq \Delta$, then $C$ itself is a
dominating set and the result follows.
Assume that $|C|\geq \Delta+1$. For every $c\in C$,
$\Delta\geq\deg_G(c)\geq |C|-1\geq\Delta$.
Hence $|C|=\Delta+1$. Every vertex in $C$ already has $\Delta$ neighbors inside $C$, so no vertex of $C$ can have a neighbor outside $C$. Since $G$ is connected, $G\cong K_{\Delta+1}$. Consequently $\gamma(G)=1\leq \Delta$.
\end{proof}

\noindent\textbf{Proof of the first assertion in Theorem~\ref{thm:P5-general}.}
If $\Delta(G)=1$, then $G\cong K_2$ and the assertion holds immediately. Suppose $\Delta(G)=2$. A connected graph with maximum degree two is either a
path or a cycle. A path $P_n$ with $n\geq5$ contains an induced $P_5$, and a
cycle $C_n$ with $n\geq6$ also contains an induced $P_5$. Therefore only
$P_3,P_4,C_3,C_4,C_5$ remain. Direct verification gives domination number at
most two in each case.

Now assume $\Delta(G)\geq3$. By Lemma~\ref{P5character}, $G$ has either a dominating clique or a dominating induced $P_3$. In the former case  Lemma~\ref{clique1} gives $\gamma(G)\leq\Delta(G)$. In the latter case the three vertices of the dominating $P_3$ form a dominating set, and hence $\gamma(G)\leq3\leq\Delta(G)$. Therefore, if $G$ is a connected $P_5$-free graph of order at least two, $\gamma(G)\leq \Delta(G)$.

Since $\Delta(G)\geq1$ and $\rho(G)\geq1$, we have
\((\Delta(G)-1)\rho(G)+1-\Delta(G)
    =(\Delta(G)-1)(\rho(G)-1)\geq0\),
which completes the inequality part of Theorem~\ref{thm:P5-general}.\qed

We next characterize the connected $P_5$-free graphs of order at
least two that attain equality in Theorem~\ref{thm:P5-general}.

\begin{lemma}\label{lem:dominating-clique-corona}
Let $G$ be a graph with maximum degree $\Delta\geq3$.
If $G$ has a dominating clique and $\gamma(G)=\Delta$, then
$G\cong K_\Delta\circ K_1$.
\end{lemma}
\begin{proof}
Note that $\Delta(G)=\Delta\geq 3$. Let $C$ be the vertex set of a dominating clique.
Since $C$ is a dominating set and a clique,
$\Delta=\gamma(G)\leq |C|\leq\Delta+1$.
If $|C|=\Delta+1$, every vertex of $C$ has degree $\Delta$
within $C$, and the domination property gives $V(G)=C$.
This would give $\gamma(G)=1$. Hence $|C|=\Delta$.

Write $C=\{c_1,\ldots,c_\Delta\}$. For each $i$, there exists
a vertex $x_i$ with $N_G[x_i]\cap C=\{c_i\}$. Otherwise,
$C\setminus\{c_i\}$ would dominate $G$. Since $C$ is a clique
of order at least three, $x_i$ lies outside $C$. The vertices
$x_i$ are distinct. Each $c_i$ has $\Delta-1$ neighbors
inside $C$, so $x_i$ is its only neighbor outside $C$.
By domination, $X=\{x_1,\ldots,x_\Delta\}=V(G)\setminus C$.

Suppose that $x_ix_j\in E(G)$ for distinct $i,j$. Then
$\{x_i\}\cup\bigl(C\setminus\{c_i,c_j\}\bigr)$
dominates $G$. The remaining clique vertices form a nonempty
set, dominate all of $C$, and dominate their respective
neighbors in $X$. The vertex $x_i$ dominates itself and $x_j$.
This gives a dominating set of size $\Delta-1$, a contradiction.
Thus $X$ is independent and $G\cong K_\Delta\circ K_1$.
\end{proof}

\noindent\textbf{Proof of the second assertion in Theorem~\ref{thm:P5-general}.}
Write $\Delta=\Delta(G)$. If $\Delta\leq2$, then $G$ is a path
or a cycle. A $P_5$-free path has order at most four, and a
$P_5$-free cycle has order at most five. The possibilities
are listed in Table~\ref{tab:p5-low-degree}. Among these graphs,
equality holds precisely for $K_2$, $P_4$, $C_4$, and $C_5$.
Here $K_2\cong K_1\circ K_1$ and $P_4\cong K_2\circ K_1$.

Now suppose that $\Delta\geq3$ and $\gamma(G)=\Delta$.
If $\Delta\geq4$, then Lemma~\ref{P5character} gives a
dominating clique, since a dominating induced $P_3$ would
give $\gamma(G)\leq3$.
For $\Delta=3$, use the characterization of Liu and Zhou
\cite{liu1994dominating}, also stated in
\cite[Theorem~2]{HP2010}. It gives either a
dominating clique or a dominating induced $C_5$.
Suppose that $C$ is a dominating induced $C_5$. Every vertex
outside $C$ has at least two neighbors on $C$. Otherwise,
such a vertex and the four consecutive cycle vertices
starting at its unique neighbor on $C$ would induce a $P_5$.
Each vertex on $C$ has at most one neighbor outside $C$.
Each vertex of $C$ already has two neighbors on $C$ and
therefore has at most one neighbor outside $C$.
Consequently, the neighborhoods on $C$ of distinct outside
vertices are disjoint, and at most five edges join $C$
to the vertices outside it.
Since every outside vertex has at least two neighbors on $C$,
there are at most two such vertices.

Any two nonadjacent vertices of $C$ dominate $C$. If there
is one outside vertex, we can choose one of its neighbors
on $C$ as one member of the pair. If there are two outside
vertices, we can choose one vertex from each of their
neighborhoods on $C$ so that the two chosen vertices are
nonadjacent. Indeed, if every vertex in one neighborhood
were adjacent to every vertex in the other, the cycle would
contain a $K_{2,2}$, since each neighborhood has size at
least two. If there are no outside vertices, any nonadjacent
pair on $C$ suffices. In every case $G$ has a dominating
set of size two, contradicting $\gamma(G)=3$.

Hence $G$ has a dominating clique whenever
$\Delta\geq3$ and $\gamma(G)=\Delta$.
Lemma~\ref{lem:dominating-clique-corona} gives
$G\cong K_\Delta\circ K_1$.

Conversely, $C_4$ and $C_5$ satisfy the equality by
Table~\ref{tab:p5-low-degree}. In $K_r\circ K_1$, every
induced path contains at most two vertices of the central
clique and at most two leaves, so the graph is $P_5$-free.
Its maximum degree is $r$. Each dominating set must meet
each of the $r$ disjoint pairs consisting of a leaf and its
neighbor, and the central clique is a dominating set.
Therefore $\gamma(K_r\circ K_1)=r=\Delta(K_r\circ K_1)$.

\begin{table}[htbp]
\centering
\begin{tabular}{lcccccc}
\hline
$G$ & $K_2$ & $P_3$ & $P_4$ & $C_3$ & $C_4$ & $C_5$ \\
\hline
$\Delta(G)$ & 1 & 2 & 2 & 2 & 2 & 2 \\
$\gamma(G)$ & 1 & 1 & 2 & 1 & 2 & 2 \\
$\gamma(G)=\Delta(G)$
    & Yes & No & Yes & No & Yes & Yes \\
\hline
\end{tabular}
\caption{Connected $P_5$-free graphs of order at least two and maximum degree at most two.}\label{tab:p5-low-degree}
\end{table}

For $G\cong K_r\circ K_1$, we have
\[
    |V(G)|=2r
    \qquad\text{and}\qquad
    |E(G)|=\binom{r}{2}+r.
\]
The edges consist of the $\binom{r}{2}$ edges of the central
clique and the $r$ edges joining its vertices to the leaves.

We next consider equality in the second inequality.
Since
$(\Delta(G)-1)\rho(G)+1-\Delta(G)
=(\Delta(G)-1)(\rho(G)-1)$,
equality holds if and only if $\Delta(G)=1$ or $\rho(G)=1$.
As $G$ is connected and has order at least two,
$\Delta(G)=1$ implies $G\cong K_2$, in which case $\rho(G)=1$.
Thus equality holds precisely when $\rho(G)=1$,
or equivalently, when $\operatorname{diam}(G)\le2$.

Finally, equality between the two endpoints of the established
inequality chain holds if and only if both inequalities are
equalities. By the characterization of equality in
$\gamma(G)\le\Delta(G)$, the candidates are $C_4$, $C_5$,
and $K_r\circ K_1$ for $r\ge1$.
Both cycles have packing number one.
In $K_r\circ K_1$, the $r$ leaves form a packing, while
$\rho(G)\le\gamma(G)=r$, so $\rho(G)=r$.
Consequently, among these coronas, both inequalities are
equalities precisely when $r=1$, which gives $K_2$.
This completes the proof of Theorem~\ref{thm:P5-general}. \qed

\section{Concluding remarks}\label{sec:conclusion}

For connected $P_6$-free subcubic graphs, the domination number
is at most four, and $C_4\circ K_1$ is the unique graph attaining
four. Apart from the three known exceptional graphs, we obtain
$\gamma(G)\leq2\rho(G)$, with equality precisely when $G$ has
diameter at most two and has no universal vertex.

For connected $P_5$-free graphs of order at least two, we obtain
the upper bound $\gamma(G)\leq\Delta(G)$. Its equality cases
are $C_4$, $C_5$, and the coronas $K_r\circ K_1$ for $r\geq1$.
Exactly three of these graphs, namely $K_2$, $C_4$, and $C_5$,
also attain $\gamma(G)=(\Delta(G)-1)\rho(G)+1$.

The subcubic constructions of Bonamy et al.~\cite{bonamy2025graph} and the cubic
counterexamples of Huh and Kim~\cite{huh2026new} show that additional
structural restrictions are needed to extend the bounds
considered here. For the factor-two bound, a natural next
step is to examine subcubic graphs that contain an induced
$P_6$ but exclude longer induced paths, with $P_7$-free graphs
providing a first case to investigate. Beyond the three
exceptional graphs in Theorem~\ref{thm:P6-subcubic}, one could seek further
obstructions to $\gamma(G)\le 2\rho(G)$ and determine
conditions under which the bound remains valid.
Our proof relies on the dominating cycle or complete
bipartite subgraph supplied by the characterization in~\cite{HP2010}.
Extending this approach would require a corresponding
description of dominating subgraphs and of the possible
attachments to them. The equality cases in such extensions
would also merit study, particularly whether equality can
occur when $\rho(G)\ge 2$, which Theorem~\ref{thm:P6-subcubic} rules out in
the $P_6$-free setting.

For the degree-dependent bound proposed in~\cite[Conjecture~2]{GomezGutierrez2025},
the cubic counterexamples in~\cite{huh2026new} rule out its validity for
all connected graphs. The remaining task is therefore to
identify larger hereditary classes on which
$\gamma(G)\le(\Delta(G)-1)\rho(G)+1$ holds.
Here it is useful to distinguish this inequality from the
stronger bound $\gamma(G)\le\Delta(G)$ proved in Theorem~\ref{thm:P5-general}.
The latter already fails for the $P_6$-free graph
$C_4\circ K_1$, whose domination number is four and maximum
degree is three. This example suggests studying which
additional forbidden induced subgraphs ensure the stronger
bound, and which allow only the weaker degree-dependent
inequality. Characterizing the equality cases in these
larger classes would help explain how the extremal
structures change when the $P_5$-free hypothesis is relaxed.

\section*{Declarations}

\begin{itemize}
	\item \textbf{Conflict of interest}\quad The authors declare that they have no known competing financial interests or personal
	relationships that could have appeared to influence the work reported in this paper.
	\item \textbf{Data availability statement}\quad This manuscript has no associated data.
\end{itemize}

\bibliographystyle{plain}
\bibliography{ref}

\end{document}